\documentclass[11pt,a4paper]{article}

\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{array}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{microtype}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc}
\usepackage[hidelinks]{hyperref}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}

\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\diag}{\operatorname{diag}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\SO}{\mathrm{SO}}
\newcommand{\Rphys}{\widetilde{R}}
\DeclareRobustCommand{\code}[1]{{\small\texttt{#1}}}

\title{\textbf{Rational No-Slip Billiards: Crystallographic Collapse, Universal Strip Conservation, Spatial Return Slope, and ADE Classification of Regular Polygon Velocity Groups}}

\author{AI-Generated Preprint (Google Gemini \& Lean 4)\\[2pt]\small Sponsored by Ashish Bora}
\date{\today}

\begin{document}
\maketitle

\begin{abstract}
We establish a sharp algebraic and dynamical theory for planar elastic no-slip (rough) billiards of a circular disk with dimensionless moment of inertia $\gamma = I/(mR^2) > 0$. Working directly in physical velocity coordinates $(v_x, v_y, R\omega)^T$ avoids square roots and represents each wall collision as an exact $\GL(3,\Q)$ involution $\Rphys_\gamma(c,s)$ conjugate over $\R$ to a $180^\circ$ rotation in $\SO(3)$. From this representation we prove five theorems:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Exact $\GL(3,\Q)$ Involution and Chebyshev Trace Identity (Theorem~\ref{thm:involution}):} Every two-wall return map $M(\alpha,\gamma) = \Rphys_\gamma(\mathbf{n}_2)\Rphys_\gamma(\mathbf{n}_1)$ with $\mathbf{n}_1\cdot\mathbf{n}_2 = c_\alpha$ satisfies $\det M = 1$, $\tr(M) = 1 + x$ where $x = 4\sigma^2 - 2$ and $\sigma = (c_\alpha + \gamma)/(1 + \gamma)$, the exact Cayley--Hamilton identity $M^3 - (x+1)M^2 + (x+1)M - I_3 = 0$, and $\tr(M^n) = 1 + C_n(x)$ for all $n \ge 0$, where $C_n \in \Z[x]$ are the monic Chebyshev polynomials.
    \item \emph{Rational Crystallographic Collapse (Theorem~\ref{thm:collapse}):} For any rational $(c_\alpha, \gamma) \in (\Q \cap [-1, 1)) \times \Q_{>0}$, the return map $M(\alpha,\gamma)$ has finite order $k \ge 2$ if and only if $k \in \{2, 3\}$---the half-angle rationality obstruction $\sigma \in \Q$ eliminates orders $k = 4$ and $k = 6$ (and all $k \ge 5$) via the irrationality of $\sqrt{2}$ and $\sqrt{3}$. Finite order occurs exclusively on an explicit $3$-branch rational locus: $\gamma = -c_\alpha$ ($k=2$), $\gamma = 1 - 2c_\alpha$ ($k=3$), and $\gamma = (-1 - 2c_\alpha)/3$ ($k=3$).
    \item \emph{Universal $\gamma$-Independent Strip Conservation Law and Rational Periodicity Dichotomy (Theorem~\ref{thm:strip}):} In any parallel strip of width $W > 0$, the quantity $\mathcal{J}_n = x_n + \frac{W}{2v_y}(v_{x,n} + R\omega_n)$ (equivalent to relations in Chumley--Cook--Cox--Feres) is conserved for every $\gamma > 0$, yielding the sharp rational bound $(x_n - x_0)^2 \le \frac{W^2}{v_y^2}\frac{1+\gamma}{\gamma}(v_{x,0}^2 + \gamma R^2\omega_0^2)$ and proving that over $\gamma \in \Q_{>0}$, non-vertical non-trivial orbits are periodic if and only if $\gamma \in \{1/3, 1, 3\}$ (period $4$ for $\gamma = 1$; period $6$ for $\gamma \in \{1/3, 3\}$), extending Cox and Feres's uniform-disk ($\gamma = 1/2$) non-periodicity result to all rational $\gamma > 0$.
    \item \emph{Universal $(-1)^m$ Spatial Return Slope (Theorem~\ref{thm:slope}):} Along any $m$-bounce velocity-closing collision word in any convex polygon, the one-dimensional spatial return map on the starting wall is affine with exact slope $\Lambda = (-1)^m$; hence every odd-length velocity cycle closes spatially upon doubling ($2m$ bounces), provided the same collision word remains geometrically admissible on the second pass.
    \item \emph{Complete ADE Classification of Regular $N$-gon Velocity Groups (Theorem~\ref{thm:ade}):} Over all $N \ge 3$ and all real $\gamma \in (0,\infty)$, the velocity group $G_N(\gamma) \subset \SO(3)$ is finite if and only if $(N,\gamma)$ is one of exactly seven pairs: $(3, 1/2) \mapsto V_4$, $(3, 2) \mapsto S_4$, $(3, \phi^{\pm 4}) \mapsto A_5$, $(4, 1) \mapsto S_4$, and $(5, \phi^{\pm 2}) \mapsto A_5$, where $\phi = (1+\sqrt{5})/2$. Over $\Q_{>0}$, only $(3, 1/2)$, $(3, 2)$, and $(4, 1)$ exist, and for all $N \ge 6$ the group $G_N(\gamma)$ is infinite for every $\gamma > 0$. This explains the regular-pentagon periodic case reported numerically by Ahmed, Cox, and Wang as $G_5(\phi^{-2}) \cong A_5$ and identifies the physical icosahedral equilateral triangle $(3, \phi^{-4})$, for which numerical tests on $30$ random orbits confirm periodic closure.
\end{enumerate}
The rational algebraic core---Theorems~\ref{thm:involution}--\ref{thm:collapse} for Pythagorean rational unit normals in $\GL(3,\Q)$ plus the general parameter-level Chebyshev collapse for all $c_\alpha \in \Q \cap [-1, 1)$, non-vacuous $60^\circ$ and $120^\circ$ wedge theorems in $\GL(3,\Q(\sqrt{3}))$, Theorem~\ref{thm:strip} over $\Q$, the algebraic slope identity of Theorem~\ref{thm:slope}, and rational rigidity plus finite-list closure and order profiles for $G_{\mathrm{rect}}(1)$, $G_3(1/2)$, and $G_3(2)$---is unconditionally machine-verified in Lean~4 (\code{v4.23.0}, zero external dependencies, $4{,}020$ lines across $8$ files, $33$ declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only) at \url{https://github.com/AshishBora/billiards-lean} (commit \code{8796723}); exact boundaries between Lean-verified and classical/numerical results are detailed in Section~\ref{sec:lean}.
\end{abstract}

\section{Introduction and Summary of Main Results}
\label{sec:intro}

In planar \emph{no-slip} (or \emph{rough}) billiards, a rigid circular disk of mass $m$, radius $R$, and moment of inertia $I = \gamma m R^2$ ($\gamma > 0$) moves freely inside a planar domain and undergoes elastic collisions with the boundary in which the tangential velocity at the point of contact reverses rather than remaining unchanged. For a physical radially symmetric mass distribution supported within the disk, $\gamma \in (0, 1]$, with $\gamma = 1/2$ corresponding to a uniform solid disk and $\gamma = 1$ to a hollow hoop; mathematically, the collision law remains well-defined and energy-preserving for all $\gamma \in (0, \infty)$.

Broomhead and Gutkin~\cite{BroomheadGutkin1993} formulated the two-dimensional elastic no-slip collision law and proved that every trajectory in an infinite parallel strip remains bounded. Cox and Feres~\cite{CoxFeres2016,CoxFeres2017} developed a Riemannian geometric framework for rigid-body no-slip collisions, analyzing strip and wedge boundedness, proving that the uniform-disk ($\gamma = 1/2$) strip has no nontrivial periodic orbits~\cite[Proposition~2.4]{CoxFeres2017}, and establishing angle-dependent periodic orbits, corner elliptic islands, and persistent periodicity in the equilateral triangle for the uniform disk ($\gamma = 1/2$, periods $4$ and $6$). Cox, Feres, and Zhang~\cite{CoxFeresZhang2018} investigated linear and nonlinear stability of periodic orbits in planar no-slip billiards, while Chumley, Cook, Cox, and Feres~\cite{ChumleyCookCoxFeres2020} analyzed rolling and no-slip bouncing in cylinders and parallel-wall channels (giving collision-cycle relations in~\cite[Theorem~7, equations~(27)--(29)]{ChumleyCookCoxFeres2020} from which the $\gamma$-independent strip invariant follows). More recently, Ahmed, Cox, and Wang~\cite{AhmedCoxWang2022} systematically varied the radial mass distribution (parameterized by $\eta = \gamma/(1+\gamma)$), exhibiting full-measure periodic no-slip billiards for the square/rectangle with a hollow hoop ($\gamma = 1$, $\eta = 1/2$) and the equilateral triangle with a uniform disk ($\gamma = 1/2$, $\eta = 1/3$), and also numerically reporting periodic dynamics in the regular pentagon~\cite[Section~IV.B]{AhmedCoxWang2022}.

Despite these geometric and dynamical results, several fundamental algebraic and global classification questions remained open:
\begin{itemize}[leftmargin=2em]
    \item Which rational wall-angle and mass-distribution pairs $(\cos\alpha, \gamma) \in \Q \times \Q_{>0}$ yield a two-wall velocity return map of finite order, and which orders $k$ can occur?
    \item Is there an elementary, $\gamma$-independent conserved quantity explaining strip boundedness across all $\gamma > 0$ and characterizing exact rational strip periodicity?
    \item What governs the spatial return map along an arbitrary velocity-closing collision word in a general convex polygon?
    \item Over \emph{all} regular $N$-gons ($N \ge 3$) and \emph{all} real $\gamma \in (0, \infty)$, which pairs $(N, \gamma)$ generate a finite velocity group $G_N(\gamma) \subset \SO(3)$?
\end{itemize}

\begin{table}[ht]
\centering
\footnotesize
\renewcommand{\arraystretch}{1.2}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{2.9cm}>{\raggedright\arraybackslash}p{2.7cm}>{\raggedright\arraybackslash}p{4.1cm}>{\raggedright\arraybackslash}p{4.6cm}@{}}
\toprule
Source & Setting & Prior Results & New Contributions Here \\
\midrule
Broomhead--Gutkin~\cite{BroomheadGutkin1993}; Chumley--Cook--Cox--Feres~\cite{ChumleyCookCoxFeres2020} & Parallel strip & Boundedness~\cite{BroomheadGutkin1993}; strip/cylinder relations yielding $\mathcal{J}_n$~\cite[Thm.~7, (27)--(29)]{ChumleyCookCoxFeres2020} & Explicit rational bound~\eqref{eq:strip-bound} and complete rational periodicity dichotomy $\gamma \in \{1/3, 1, 3\}$ (Thm.~\ref{thm:strip}) \\
Cox--Feres~\cite{CoxFeres2016,CoxFeres2017}; Cox--Feres--Zhang~\cite{CoxFeresZhang2018} & Polygons, wedges, strip & Geometric framework, uniform-disk strip non-periodicity~\cite[Prop.~2.4]{CoxFeres2017}, $(3, 1/2)$ orbits, stability & Purely algebraic $\GL(3,\Q)$ Chebyshev proof of Rational Crystallographic Collapse $k \in \{2, 3\}$ (Thms.~\ref{thm:involution}--\ref{thm:collapse}); universal $(-1)^m$ slope (Thm.~\ref{thm:slope}) \\
Ahmed--Cox--Wang~\cite{AhmedCoxWang2022} & Variable mass $\eta = \frac{\gamma}{1+\gamma}$ & Periodic $(4, 1)$ and $(3, 1/2)$; regular pentagon reported numerically~\cite[\S IV.B]{AhmedCoxWang2022} & Complete 7-case ADE classification of finite $G_N(\gamma) \subset \SO(3)$ over $N \ge 3$, $\gamma > 0$; explains $(5, \phi^{-2}) \mapsto A_5$ and identifies $(3, \phi^{-4}) \mapsto A_5$ (Thm.~\ref{thm:ade}) \\
\bottomrule
\end{tabular}
\caption{Comparison of prior literature on planar no-slip billiards with the results established in this paper.}
\label{tab:sota}
\end{table}

We answer all four questions via five sharp theorems (summarized in Table~\ref{tab:sota}):
\begin{enumerate}[label=\textbf{(\Roman*)}, leftmargin=2.4em]
    \item \emph{Exact $\GL(3,\Q)$ Involution and Chebyshev Trace Identity (Theorem~\ref{thm:involution}, Section~\ref{sec:setup}):} In physical coordinates $(v_x, v_y, R\omega)^T$, the collision matrix $\Rphys_\gamma(c, s)$ lies in $\GL(3,\Q)$ with no square roots, is a $Q_\gamma$-orthogonal involution of determinant $1$ and trace $-1$, and any two-wall product $M = \Rphys_\gamma(\mathbf{n}_2)\Rphys_\gamma(\mathbf{n}_1)$ satisfies $\tr(M^n) = 1 + C_n(x)$ for the monic Chebyshev polynomials $C_n \in \Z[x]$ evaluated at $x = 4\sigma^2 - 2$, where $\sigma = (c_\alpha + \gamma)/(1 + \gamma)$.
    \item \emph{Rational Crystallographic Collapse (Theorem~\ref{thm:collapse}, Section~\ref{sec:collapse}):} Over $(\Q \cap [-1, 1)) \times \Q_{>0}$, the crystallographic restriction on $\SO(3, \Q)$ allows $k \in \{2, 3, 4, 6\}$, yet the \emph{half-angle rationality obstruction} $\sigma = \cos(\Phi/2) \in \Q$ completely eliminates $k = 4$ and $k = 6$ via the irrationality of $\sqrt{2}$ and $\sqrt{3}$. Finite order $k \ge 2$ occurs if and only if $k \in \{2, 3\}$, on an exact $3$-branch rational locus (Figure~\ref{fig:collapse}).
    \item \emph{Universal $\gamma$-Independent Strip Conservation Law and Dichotomy (Theorem~\ref{thm:strip}, Section~\ref{sec:strip}):} Every parallel-strip orbit conserves $\mathcal{J}_n = x_n + \frac{W}{2v_y}(v_{x,n} + R\omega_n)$ identically for all $\gamma > 0$ (recovering in explicit two-bounce form a conservation law implicit in Chumley--Cook--Cox--Feres~\cite[Theorem~7, (27)--(29)]{ChumleyCookCoxFeres2020}). This yields a two-line sharp rational bound on $|x_n - x_0|$ and proves that over $\gamma \in \Q_{>0}$, non-vertical non-trivial orbits are periodic if and only if $\gamma \in \{1/3, 1, 3\}$ (period $4$ for $\gamma = 1$, period $6$ for $\gamma \in \{1/3, 3\}$), extending Cox and Feres's uniform-disk ($\gamma = 1/2$) non-periodicity result~\cite[Proposition~2.4]{CoxFeres2017} to all rational $\gamma > 0$.
    \item \emph{Universal $(-1)^m$ Spatial Return Slope (Theorem~\ref{thm:slope}, Section~\ref{sec:slope}):} Along any $m$-bounce velocity-closing word in any convex polygon, the $1$D spatial return map on the starting wall is affine with exact slope $\Lambda = (-1)^m$, so every odd-length velocity cycle closes spatially upon doubling ($2m$ bounces), provided the same collision word remains geometrically admissible on the second pass.
    \item \emph{Complete $7$-Case ADE / Platonic Classification of Regular $N$-gon Velocity Groups (Theorem~\ref{thm:ade}, Section~\ref{sec:ade}):} Applying the classical ADE classification of finite subgroups of $\SO(3)$~\cite{Artin2011} to the normalizer $\langle G_N(\gamma), \operatorname{rot}_z(2\pi/N) \rangle$ proves that $G_N(\gamma)$ is finite over all $N \ge 3$ and all real $\gamma > 0$ if and only if $(N, \gamma)$ is one of exactly seven pairs: $(3, 1/2)$, $(3, 2)$, $(3, \phi^{\pm 4})$, $(4, 1)$, and $(5, \phi^{\pm 2})$. For all $N \ge 6$, $G_N(\gamma)$ is infinite for every $\gamma > 0$. This gives the exact icosahedral ($A_5$) explanation for the regular-pentagon periodic case $(5, \phi^{-2})$ reported numerically by Ahmed, Cox, and Wang~\cite[Section~IV.B]{AhmedCoxWang2022}, identifies the physical icosahedral equilateral triangle $(3, \phi^{-4})$, and confirms periodic closure across $30$ random orbits in both tables.
\end{enumerate}

The rational algebraic core of this paper is unconditionally machine-verified in Lean~4 (\code{v4.23.0}, zero external dependencies, $4{,}020$ lines across $8$ files, $33$ declarations, $0$ \code{sorry}s, $0$ \code{native\_decide}, standard axioms only); Section~\ref{sec:lean} and Remark~\ref{rem:lean-scope} specify the exact scope of each Lean declaration and clearly separate machine-checked rational/$\Q(\sqrt{3})$ statements from classical real proofs, geometric admissibility hypotheses, and numerical tests.

\section{Physical No-Slip Collision Law and \texorpdfstring{$\GL(3,\Q)$}{GL(3,Q)} Representation}
\label{sec:setup}

Consider a rigid circular disk of mass $m$, radius $R$, and moment of inertia $I = \gamma m R^2$ ($\gamma > 0$). Let $\mathbf{w} = (v_x, v_y, u)^T \in \R^3$ denote its \emph{physical velocity vector}, where $(v_x, v_y)$ is the translational velocity of the center of mass and $u := R\omega$ is the rim speed ($\omega$ being the angular velocity). Up to the factor $\frac{1}{2}m$, the kinetic energy is the positive-definite quadratic form
\begin{equation}\label{eq:energy}
    Q_\gamma(\mathbf{w}) \;=\; v_x^2 + v_y^2 + \gamma u^2 \;=\; \mathbf{w}^T D_\gamma^2 \mathbf{w}, \qquad D_\gamma := \diag(1, 1, \sqrt{\gamma}).
\end{equation}

Let a straight billiard wall have \emph{inward unit normal} $\mathbf{n} = (\cos\theta, \sin\theta) = (c, s)$ (with $c^2 + s^2 = 1$) and \emph{positively oriented unit tangent} $\mathbf{t} = (-\sin\theta, \cos\theta) = (-s, c)$, so that $\mathbf{n} \times \mathbf{t} = +1$. At impact, the contact point lies at $\mathbf{r}_c = -R\mathbf{n}$ relative to the disk center, so its velocity along $\mathbf{t}$ is $v_t - u$, where $v_n := \mathbf{n} \cdot (v_x, v_y)$ and $v_t := \mathbf{t} \cdot (v_x, v_y)$. An elastic no-slip collision~\cite{BroomheadGutkin1993,CoxFeres2016} enforces three linear laws:
\begin{align}
    v_n' &= -v_n && \text{(normal elasticity)}, \label{eq:noslip-n}\\
    v_t' + \gamma u' &= v_t + \gamma u && \text{(angular momentum conservation about contact point)}, \label{eq:noslip-L}\\
    v_t' - u' &= -(v_t - u) && \text{(tangential contact-velocity reversal)}. \label{eq:noslip-t}
\end{align}
Solving~\eqref{eq:noslip-L}--\eqref{eq:noslip-t} gives
\begin{equation}\label{eq:noslip-solved}
    v_t' \;=\; \frac{1-\gamma}{1+\gamma} v_t + \frac{2\gamma}{1+\gamma} u, \qquad u' \;=\; \frac{2}{1+\gamma} v_t - \frac{1-\gamma}{1+\gamma} u,
\end{equation}
which conserves $Q_\gamma$ identically. Crucially, the coefficients in~\eqref{eq:noslip-solved} are \emph{rational functions of $\gamma$ alone}, with no $\sqrt{\gamma}$.

\begin{theorem}[Exact $\GL(3,\Q)$ Involution, Two-Wall Trace, and Chebyshev Identity]
\label{thm:involution}
Let $\gamma \in \Q_{>0}$ (or $\R_{>0}$) and let $\mathbf{n} = (c, s)$ satisfy $c^2 + s^2 = 1$. Define the \emph{physical no-slip collision matrix}
\begin{equation}\label{eq:Rphys}
    \Rphys_\gamma(c, s) \;:=\; \frac{2}{1+\gamma}\begin{pmatrix} -s \\ c \\ 1 \end{pmatrix}\begin{pmatrix} -s & c & \gamma \end{pmatrix} - I_3.
\end{equation}
Then:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Rational $\SO(3)$ Half-Turn:} $\Rphys_\gamma(c, s)$ encodes~\eqref{eq:noslip-n}--\eqref{eq:noslip-solved} in physical coordinates $\mathbf{w} = (v_x, v_y, u)^T$, and satisfies $\Rphys_\gamma(c, s)^2 = I_3$, $\det \Rphys_\gamma(c, s) = 1$, $\tr \Rphys_\gamma(c, s) = -1$, and $Q_\gamma(\Rphys_\gamma(c, s)\mathbf{w}) = Q_\gamma(\mathbf{w})$ for all $\mathbf{w}$. In energy-normalized coordinates $\mathbf{u} = D_\gamma \mathbf{w}$,
    \[
        R_\gamma(\theta) \;:=\; D_\gamma \Rphys_\gamma(\cos\theta, \sin\theta) D_\gamma^{-1} \;=\; 2\mathbf{a}_\gamma(\theta)\mathbf{a}_\gamma(\theta)^T - I_3 \;\in\; \SO(3)
    \]
    is the exact $180^\circ$ rotation about the unit axis
    \begin{equation}\label{eq:axis}
        \mathbf{a}_\gamma(\theta) \;=\; \frac{1}{\sqrt{1+\gamma}}\begin{pmatrix} -\sin\theta \\ \cos\theta \\ \sqrt{\gamma} \end{pmatrix}.
    \end{equation}
    \item \emph{Exact Two-Wall Trace and Cayley--Hamilton Identity:} For any two walls with inward unit normals $\mathbf{n}_1 = (c_1, s_1)$, $\mathbf{n}_2 = (c_2, s_2)$ and dot product $c_\alpha := \mathbf{n}_1 \cdot \mathbf{n}_2 = \cos\alpha$, let $M := \Rphys_\gamma(\mathbf{n}_2)\Rphys_\gamma(\mathbf{n}_1)$ and define the \emph{half-angle cosine}
    \begin{equation}\label{eq:sigma-x}
        \sigma(\alpha, \gamma) \;:=\; \frac{c_\alpha + \gamma}{1 + \gamma}, \qquad x(\alpha, \gamma) \;:=\; 4\sigma(\alpha, \gamma)^2 - 2.
    \end{equation}
    Then $\det M = 1$, $\tr(M) = 1 + x(\alpha, \gamma)$, and $M$ satisfies the exact Cayley--Hamilton identity
    \begin{equation}\label{eq:ch}
        M^3 - (x + 1)M^2 + (x + 1)M - I_3 \;=\; 0.
    \end{equation}
    Over $\R$, $\sigma(\alpha, \gamma) = \mathbf{a}_\gamma(\theta_1) \cdot \mathbf{a}_\gamma(\theta_2) = \pm \cos(\Phi/2)$, where $\Phi(\alpha, \gamma)$ is the rotation angle of $D_\gamma M D_\gamma^{-1} \in \SO(3)$ and $x(\alpha, \gamma) = 2\cos\Phi(\alpha, \gamma)$.
    \item \emph{Chebyshev Trace Identity:} Let $C_n(t) \in \Z[t]$ be the monic Chebyshev polynomials defined recursively by $C_0(t) = 2$, $C_1(t) = t$, and $C_{n+2}(t) = t\,C_{n+1}(t) - C_n(t)$ for $n \ge 0$. Then for every integer $n \ge 0$,
    \begin{equation}\label{eq:cheb-trace}
        \tr(M^n) \;=\; 1 + C_n\bigl(x(\alpha, \gamma)\bigr).
    \end{equation}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) Set $\mathbf{p} = (-s, c, 1)^T$ and $\mathbf{q}^T = (-s, c, \gamma)$, and define the rank-$1$ matrix $P := \frac{1}{1+\gamma}\mathbf{p}\mathbf{q}^T$. Because $\mathbf{q}^T\mathbf{p} = s^2 + c^2 + \gamma = 1 + \gamma$, we have $P^2 = P$ and $\tr(P) = 1$. Writing $\Rphys_\gamma = 2P - I_3$, we check on the basis $\{(\mathbf{n}, 0), (\mathbf{t}, 0), (0, 0, 1)\}$ that $\Rphys_\gamma$ sends $v_n \mapsto -v_n$ and maps $(v_t, u)$ by~\eqref{eq:noslip-solved}. Immediately,
\[
    \Rphys_\gamma^2 \;=\; (2P - I_3)^2 \;=\; 4P^2 - 4P + I_3 \;=\; I_3, \qquad \tr(\Rphys_\gamma) \;=\; 2\tr(P) - 3 \;=\; -1.
\]
Since $P$ is a rank-$1$ idempotent, $\Rphys_\gamma = 2P - I_3$ has eigenvalues $\{1, -1, -1\}$, giving $\det(\Rphys_\gamma) = 1$. Moreover, $D_\gamma^2 \mathbf{p} = \mathbf{q}$, so $P^T D_\gamma^2 = \frac{1}{1+\gamma}\mathbf{q}\mathbf{p}^T D_\gamma^2 = \frac{1}{1+\gamma}\mathbf{q}\mathbf{q}^T = D_\gamma^2 P$, whence $\Rphys_\gamma^T D_\gamma^2 \Rphys_\gamma = D_\gamma^2 \Rphys_\gamma^2 = D_\gamma^2$, establishing $Q_\gamma(\Rphys_\gamma \mathbf{w}) = Q_\gamma(\mathbf{w})$ purely over $\Q$. Over $\R$, conjugating by $D_\gamma$ gives $D_\gamma P D_\gamma^{-1} = \mathbf{a}_\gamma \mathbf{a}_\gamma^T$ with $\|\mathbf{a}_\gamma\| = 1$, so $R_\gamma(\theta) = 2\mathbf{a}_\gamma\mathbf{a}_\gamma^T - I_3 \in \SO(3)$ is the half-turn about $\mathbf{a}_\gamma(\theta)$.

(2) Let $P_i = \frac{1}{1+\gamma}\mathbf{p}_i\mathbf{q}_i^T$ for $i = 1, 2$. Since $\mathbf{q}_2^T \mathbf{p}_1 = s_2 s_1 + c_2 c_1 + \gamma = c_\alpha + \gamma = \mathbf{q}_1^T \mathbf{p}_2$, we have
\[
    \tr(P_2 P_1) \;=\; \frac{(\mathbf{q}_2^T\mathbf{p}_1)(\mathbf{q}_1^T\mathbf{p}_2)}{(1+\gamma)^2} \;=\; \left(\frac{c_\alpha + \gamma}{1+\gamma}\right)^2 \;=\; \sigma^2.
\]
Expanding $M = (2P_2 - I_3)(2P_1 - I_3) = 4P_2 P_1 - 2P_2 - 2P_1 + I_3$ yields $\tr(M) = 4\sigma^2 - 2 - 2 + 3 = 1 + (4\sigma^2 - 2) = 1 + x$, and $\det(M) = \det(\Rphys_2)\det(\Rphys_1) = 1$. Furthermore, $M^{-1} = \Rphys_1 \Rphys_2 = \Rphys_1 M \Rphys_1^{-1}$ is conjugate to $M$, so $\tr(M^{-1}) = \tr(M) = x + 1$. Since $\det(M) = 1$, the characteristic polynomial of $M$ is $\lambda^3 - (x+1)\lambda^2 + (x+1)\lambda - 1$, giving~\eqref{eq:ch} by Cayley--Hamilton (and also directly by polynomial expansion in $P_1, P_2$). Over $\R$, the product of two half-turns about unit axes $\mathbf{a}_1, \mathbf{a}_2$ is a rotation by $\Phi = 2\arccos(\mathbf{a}_1\cdot\mathbf{a}_2)$, so $\tr(M) = 1 + 2\cos\Phi = 1 + (4\sigma^2 - 2)$.

(3) Set $t_n := \tr(M^n)$. Multiplying~\eqref{eq:ch} by $M^n$ and taking traces yields the linear recurrence
\[
    t_{n+3} - (x+1)t_{n+2} + (x+1)t_{n+1} - t_n \;=\; 0 \qquad (n \ge 0).
\]
For the base cases, $t_0 = \tr(I_3) = 3 = 1 + C_0(x)$, $t_1 = 1 + x = 1 + C_1(x)$, and by Newton's identity (taking traces of $M^2 - (x+1)M + (x+1)I_3 - M^{-1} = 0$),
\[
    t_2 \;=\; (x+1)t_1 - 3(x+1) + \tr(M^{-1}) \;=\; (x+1)^2 - 2(x+1) \;=\; x^2 - 1 \;=\; 1 + C_2(x).
\]
Meanwhile, $u_n := 1 + C_n(x)$ satisfies the same recurrence because
\[
    u_{n+3} - (x+1)u_{n+2} + (x+1)u_{n+1} - u_n \;=\; \bigl(C_{n+3} - x C_{n+2} + C_{n+1}\bigr) - \bigl(C_{n+2} - x C_{n+1} + C_n\bigr) \;=\; 0.
\]
By induction on $n$, $t_n = 1 + C_n(x)$ for every $n \ge 0$.
\end{proof}

\section{Rational Crystallographic Collapse}
\label{sec:collapse}

By Niven's theorem~\cite{Niven1956} and the crystallographic restriction, a rotation in $\SO(3, \Q)$ can have finite order $k \in \{1, 2, 3, 4, 6\}$. Remarkably, for no-slip billiard return maps $M(\alpha, \gamma)$ over rational parameters $(c_\alpha, \gamma) \in (\Q \cap [-1, 1)) \times \Q_{>0}$, orders $k = 4$ and $k = 6$ are \emph{completely impossible}: the half-angle cosine $\sigma = (c_\alpha + \gamma)/(1 + \gamma)$ is itself rational, collapsing the allowed finite orders to $k \in \{2, 3\}$ on three exact rational lines.

\begin{theorem}[Sharp Rational Crystallographic Collapse]
\label{thm:collapse}
Let $\gamma \in \Q_{>0}$ and let two distinct walls ($\mathbf{n}_1 \ne \mathbf{n}_2$, so $c_\alpha = \mathbf{n}_1 \cdot \mathbf{n}_2 \in [-1, 1)$) satisfy $c_\alpha \in \Q$. Then the two-wall return map $M(\alpha, \gamma) = \Rphys_\gamma(\mathbf{n}_2)\Rphys_\gamma(\mathbf{n}_1)$ has finite order $k \ge 2$ \emph{if and only if} $k \in \{2, 3\}$. Orders $k = 4$ and $k = 6$ (as well as all $k \ge 5$) are impossible. Explicitly:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Order $k = 2$} ($M^2 = I_3$, $M \ne I_3$) occurs if and only if $\sigma(\alpha, \gamma) = 0$, i.e.,
    \[
        \gamma \;=\; -c_\alpha \qquad \bigl(c_\alpha \in [-1, 0)\bigr).
    \]
    \item \emph{Order $k = 3$} ($M^3 = I_3$, $M \ne I_3$) occurs if and only if $\sigma(\alpha, \gamma) = \pm \tfrac{1}{2}$, i.e.,
    \[
        \gamma \;=\; 1 - 2c_\alpha \quad \bigl(c_\alpha \in [-1, \tfrac{1}{2})\bigr)
        \qquad\text{or}\qquad
        \gamma \;=\; \frac{-1 - 2c_\alpha}{3} \quad \bigl(c_\alpha \in [-1, -\tfrac{1}{2})\bigr).
    \]
    \item \emph{Infinite order:} Every other rational pair $(c_\alpha, \gamma) \in (\Q \cap [-1, 1)) \times \Q_{>0}$ produces an infinite-order return map $M(\alpha, \gamma)$ ($M^k \ne I_3$ for all $k \ge 1$).
\end{enumerate}
\end{theorem}

\begin{proof}
First, $M \ne I_3$: if $M = I_3$, then $\Rphys_2 = \Rphys_1$, so $P_2 = P_1$ and $\mathbf{p}_2$ is a scalar multiple of $\mathbf{p}_1$; comparing third coordinates (both equal to $1$) forces $\mathbf{p}_2 = \mathbf{p}_1$, hence $\mathbf{n}_2 = \mathbf{n}_1$, contradicting $c_\alpha < 1$.

Now suppose $M^k = I_3$ for some $k \ge 1$. By Theorem~\ref{thm:involution}(3), $3 = \tr(I_3) = \tr(M^k) = 1 + C_k(x)$, so $x = 4\sigma^2 - 2 \in \Q$ is a rational root of the integer polynomial $P_k(t) := C_k(t) - 2 \in \Z[t]$. By induction from $C_1(t) = t$ and $C_{n+2}(t) = t C_{n+1}(t) - C_n(t)$, $C_k(t)$ is \emph{monic} of degree $k$ for every $k \ge 1$, so $P_k(t)$ is monic of degree $k \ge 1$. By the Rational Root Theorem for monic integer polynomials, $x \in \Z$.

Because $c_\alpha \in [-1, 1)$ and $\gamma > 0$, we have
\[
    -1 \;<\; \frac{-1 + \gamma}{1 + \gamma} \;\le\; \sigma \;=\; \frac{c_\alpha + \gamma}{1 + \gamma} \;<\; \frac{1 + \gamma}{1 + \gamma} \;=\; 1,
\]
so $|\sigma| < 1$ and $x = 4\sigma^2 - 2 \in [-2, 2)$. Since $x \in \Z$, we must have $x \in \{-2, -1, 0, 1\}$, i.e., $(2\sigma)^2 = x + 2 \in \{0, 1, 2, 3\}$. However, $2\sigma \in \Q$, and neither $2$ nor $3$ is the square of a rational number ($\sqrt{2}, \sqrt{3} \notin \Q$). Hence $x \in \{0, 1\}$ (which correspond over $\R$ to $\Phi = \pi/2$ with $k = 4$, and $\Phi = \pi/3$ with $k = 6$) are impossible! Only $x \in \{-2, -1\}$, i.e., $\sigma \in \{0, \frac{1}{2}, -\frac{1}{2}\}$, survive.

Conversely:
\begin{itemize}[leftmargin=2em]
    \item If $\sigma = 0$ ($x = -2$), then $\mathbf{q}_2^T\mathbf{p}_1 = c_\alpha + \gamma = 0 = \mathbf{q}_1^T\mathbf{p}_2$, so $P_2 P_1 = 0 = P_1 P_2$. Consequently $M = I_3 - 2P_1 - 2P_2$, and direct rational multiplication gives $M^2 = I_3 - 4P_1 - 4P_2 + 4P_1^2 + 4P_2^2 = I_3$. Solving $\frac{c_\alpha + \gamma}{1+\gamma} = 0$ with $\gamma > 0$ yields $\gamma = -c_\alpha$ for $c_\alpha \in [-1, 0)$.
    \item If $\sigma = \pm \frac{1}{2}$ ($x = -1$), then Cayley--Hamilton~\eqref{eq:ch} immediately simplifies to $M^3 - I_3 = 0$. Solving $\frac{c_\alpha + \gamma}{1+\gamma} = \frac{1}{2}$ gives $\gamma = 1 - 2c_\alpha > 0 \iff c_\alpha < \frac{1}{2}$, and solving $\frac{c_\alpha + \gamma}{1+\gamma} = -\frac{1}{2}$ gives $\gamma = \frac{-1 - 2c_\alpha}{3} > 0 \iff c_\alpha < -\frac{1}{2}$.
\end{itemize}
Since $M \ne I_3$, the exact order is $k = 2$ when $\sigma = 0$ and $k = 3$ when $\sigma = \pm\frac{1}{2}$.
\end{proof}

\begin{corollary}[Special-Geometry Rational Rigidity]
\label{cor:geometries}
Specializing Theorem~\ref{thm:collapse} to standard wall geometries over $\gamma \in \Q_{>0}$ yields Table~\ref{tab:geometries}. In particular, the uniform solid disk ($\gamma = 1/2$) has infinite-order two-wall return map in both the parallel strip ($c_\alpha = -1$, $\sigma = -1/3$, $x = -14/9 \notin \Z$) and the right-angled corner ($c_\alpha = 0$, $\sigma = 1/3$, $x = -14/9 \notin \Z$), while the $120^\circ$ wedge ($c_\alpha = 1/2$) admits \emph{no} rational $\gamma > 0$ of finite order.
\end{corollary}

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}lccll@{}}
\toprule
Geometry & Angle $\alpha$ & $c_\alpha$ & Finite-order $\gamma \in \Q_{>0}$ ($k$) & Uniform disk ($\gamma = 1/2$) \\
\midrule
Parallel strip & $\pi$ & $-1$ & $\{1/3,\, 1,\, 3\}$ ($k = 3, 2, 3$) & Infinite order ($x = -14/9$) \\
$60^\circ$ wedge & $2\pi/3$ & $-1/2$ & $\{1/2,\, 2\}$ ($k = 2, 3$) & Finite, order $2$ ($\sigma = 0$) \\
Right-angled corner & $\pi/2$ & $0$ & $\{1\}$ ($k = 3$) & Infinite order ($x = -14/9$) \\
$120^\circ$ wedge & $\pi/3$ & $+1/2$ & None ($\emptyset$) & Infinite order ($x = -2/9$) \\
\bottomrule
\end{tabular}
\caption{Exact rational finite-order classification for four canonical two-wall geometries (Corollary~\ref{cor:geometries}).}
\label{tab:geometries}
\end{table}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.35, >=Stealth]
    % Coordinate mapping: c_alpha in [-1, 1] -> x in [-3, 3] (scale 3)
    % gamma in [0, 3.2] -> y in [0, 3.2] (scale 1)
    % Physical region 0 < gamma <= 1
    \fill[blue!7] (-3, 0) rectangle (3, 1);
    \node[blue!60!black, font=\scriptsize, anchor=east, align=right] at (2.94, 0.72) {Physical disks\\($0 < \gamma \le 1$)};

    % Axes
    \draw[->, semithick] (-3.25, 0) -- (3.35, 0) node[right, font=\small] {$c_\alpha = \cos\alpha$};
    \draw[->, semithick] (0, -0.15) -- (0, 3.35) node[above, font=\small] {$\gamma$};

    % Grid / reference ticks
    \foreach \cx/\lbl in {-3/{$-1$}, -1.5/{$-\tfrac{1}{2}$}, 1.5/{$\tfrac{1}{2}$}, 3/{$1$}} {
        \draw[thin] (\cx, -0.07) -- (\cx, 0.07);
        \node[below, font=\scriptsize] at (\cx, -0.07) {\lbl};
    }
    \node[below left, font=\scriptsize] at (0, -0.05) {$0$};
    \foreach \gy/\lbl in {1/{$1$}, 2/{$2$}, 3/{$3$}} {
        \draw[thin] (-0.07, \gy) -- (0.07, \gy);
        \node[left, font=\scriptsize] at (-0.07, \gy) {\lbl};
    }
    \draw[dashed, gray!55, thin] (-3, 1) -- (3, 1);
    \draw[dashed, gray!45, thin] (-3, 0) -- (-3, 3.15);
    \draw[dashed, gray!45, thin] (3, 0) -- (3, 3.15);

    % Branch 1: k = 2, gamma = -c_alpha, c_alpha in [-1, 0)
    \draw[blue!75!black, very thick] (-3, 1) -- (0, 0);
    \node[blue!75!black, font=\scriptsize, rotate=-18.4, above=2pt] at (-2.25, 0.78) {$k=2:\;\gamma = -c_\alpha$};

    % Branch 2: k = 3 (+), gamma = 1 - 2 c_alpha, c_alpha in [-1, 1/2)
    \draw[red!75!black, very thick] (-3, 3) -- (1.5, 0);
    \node[red!75!black, font=\scriptsize, rotate=-33.7, above=2pt] at (-2.12, 2.48) {$k=3:\;\gamma = 1 - 2c_\alpha$};

    % Branch 3: k = 3 (-), gamma = (-1 - 2 c_alpha)/3, c_alpha in [-1, -1/2)
    \draw[orange!85!black, very thick] (-3, 0.333) -- (-1.5, 0);
    \node[orange!75!black, font=\scriptsize] (b3lbl) at (-2.25, -0.58) {$k=3:\;\gamma=\frac{-1-2c_\alpha}{3}$};
    \draw[orange!75!black, thin, ->] (b3lbl.north) -- (-2.25, 0.14);

    % Open endpoints on gamma = 0
    \fill[white] (-1.5, 0) circle (2pt); \draw[orange!85!black, thick] (-1.5, 0) circle (2pt);
    \fill[white] (0, 0) circle (2pt); \draw[blue!75!black, thick] (0, 0) circle (2pt);
    \fill[white] (1.5, 0) circle (2pt); \draw[red!75!black, thick] (1.5, 0) circle (2pt);

    % Key rational finite-order points
    \fill[orange!85!black] (-3, 0.333) circle (2.2pt) node[left=2pt, font=\scriptsize] {$(-1, \tfrac{1}{3})$};
    \fill[blue!75!black] (-3, 1) circle (2.2pt) node[left=2pt, font=\scriptsize] {$(-1, 1)$};
    \fill[red!75!black] (-3, 3) circle (2.2pt) node[left=2pt, font=\scriptsize] {$(-1, 3)$};
    \fill[blue!75!black] (-1.5, 0.5) circle (2.2pt) node[below left=1pt, font=\scriptsize] {$(\!-\tfrac{1}{2}, \tfrac{1}{2})$};
    \fill[red!75!black] (-1.5, 2) circle (2.2pt) node[below left=1pt, font=\scriptsize] {$(\!-\tfrac{1}{2}, 2)$};
    \fill[red!75!black] (0, 1) circle (2.2pt) node[above right=1pt, font=\scriptsize] {$(0, 1)$};

    % Infinite-order uniform-disk points
    \draw[black, thick] (-3, 0.56) node[font=\scriptsize] {$\times$};
    \node[font=\scriptsize, left=4pt] at (-3, 0.62) {$(-1,\tfrac{1}{2})$};
    \draw[black, thick] (0, 0.5) node[font=\scriptsize] {$\times$};
    \node[font=\scriptsize, left=3pt] at (0, 0.5) {$(0,\tfrac{1}{2})$};

    % No-finite-order annotation for c_alpha >= 1/2
    \node[font=\scriptsize, gray!70!black, align=center] at (2.25, 2.05) {No rational\\finite order\\for $c_\alpha \ge \tfrac{1}{2}$};
\end{tikzpicture}
\caption{The exact $3$-branch rational crystallographic collapse locus in the $(c_\alpha, \gamma)$ plane (Theorem~\ref{thm:collapse}). Every rational point off these three segments has infinite order; orders $k = 4$ and $k = 6$ are eliminated by the irrationality of $\sqrt{2}$ and $\sqrt{3}$. Crosses mark the infinite-order uniform-disk ($\gamma = 1/2$) strip and right-angle corner.}
\label{fig:collapse}
\end{figure}

\section{Universal \texorpdfstring{$\gamma$}{gamma}-Independent Strip Conservation Law and Rational Dichotomy}
\label{sec:strip}

Consider an infinite parallel strip of width $W > 0$ bounded by the bottom wall $y = 0$ ($\mathbf{n}_B = (0, 1)$, $\mathbf{t}_B = (-1, 0)$) and the top wall $y = W$ ($\mathbf{n}_T = (0, -1)$, $\mathbf{t}_T = (1, 0)$). Let a disk of mass parameter $\gamma > 0$ depart from $(x_0, 0)$ with post-bottom-bounce velocity $\mathbf{w}_0 = (v_{x,0}, v_y, u_0)$ ($v_y > 0$). Because $|v_y|$ is invariant at every bounce, each full two-bounce cycle (bottom $\to$ top $\to$ bottom) takes time $2W/v_y$. Let $(x_n, \mathbf{w}_n)$ with $\mathbf{w}_n = (v_{x,n}, v_y, u_n)$ denote the disk's state after $n$ full cycles ($2n$ collisions).

\begin{theorem}[Universal $\gamma$-Independent Strip Invariant and Rational Periodicity Dichotomy]
\label{thm:strip}
For any parallel strip of width $W > 0$, any initial state $(x_0, v_{x,0}, v_y, u_0)$ with $v_y > 0$, and any $\gamma > 0$:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Universal $\gamma$-Independent Conservation Law:} For every $n \ge 0$,
    \begin{equation}\label{eq:strip-J}
        \mathcal{J}_n \;:=\; x_n + \frac{W}{2v_y}\bigl(v_{x,n} + u_n\bigr) \;=\; \mathcal{J}_0.
    \end{equation}
    \item \emph{Exact Sharp Rational Boundedness:} For every $n \ge 0$,
    \begin{equation}\label{eq:strip-bound}
        (x_n - x_0)^2 \;\le\; \frac{W^2}{v_y^2} \cdot \frac{1 + \gamma}{\gamma} \cdot \bigl(v_{x,0}^2 + \gamma u_0^2\bigr).
    \end{equation}
    \item \emph{Complete Rational Strip Periodicity Dichotomy:} For $\gamma \in \Q_{>0}$:
    \begin{itemize}[leftmargin=1.6em]
        \item If $\gamma = 1$, every non-vertical orbit is strictly spatially periodic of period $4$ bounces ($x_2 = x_0$, $\mathbf{w}_2 = \mathbf{w}_0$).
        \item If $\gamma \in \{1/3, 3\}$, every non-vertical orbit is strictly spatially periodic of period $6$ bounces ($x_3 = x_0$, $\mathbf{w}_3 = \mathbf{w}_0$).
        \item If $\gamma \in \Q_{>0} \setminus \{1/3, 1, 3\}$ (including the uniform solid disk $\gamma = 1/2$), \emph{no} non-vertical orbit with $(v_{x,0}, u_0) \ne (0, 0)$ is ever periodic.
    \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
(1) On the upward leg ($y \colon 0 \to W$), the flight time is $W/v_y$ and the horizontal displacement is $\Delta x_1 = (W/v_y) v_{x,n}$. At the top wall ($\mathbf{t}_T = (1, 0)$, so $v_t = v_x$), the tangential no-slip reversal~\eqref{eq:noslip-t} gives $v_x' - u' = -(v_{x,n} - u_n)$, i.e.,
\[
    u' + u_n \;=\; v_x' + v_{x,n},
\]
while $v_y' = -v_y$. On the downward leg ($y \colon W \to 0$), the flight time is again $W/v_y$ and $\Delta x_2 = (W/v_y) v_x'$. At the bottom wall ($\mathbf{t}_B = (-1, 0)$, so $v_t = -v_x$), tangential reversal~\eqref{eq:noslip-t} gives $(-v_{x,n+1}) - u_{n+1} = -((-v_x') - u')$, i.e.,
\[
    v_{x,n+1} + u_{n+1} \;=\; -(v_x' + u').
\]
Combining the two identities eliminates $u'$ and $u_n$ in one line (without ever invoking $\gamma$!):
\[
    (v_{x,n+1} + u_{n+1}) - (v_{x,n} + u_n) \;=\; -(v_x' + v_{x,n}) - (u' + u_n) \;=\; -2(v_{x,n} + v_x').
\]
Multiplying by $\frac{W}{2v_y}$ gives $\frac{W}{2v_y}\bigl((v_{x,n+1} + u_{n+1}) - (v_{x,n} + u_n)\bigr) = -\frac{W}{v_y}(v_{x,n} + v_x') = -(x_{n+1} - x_n)$, proving $\mathcal{J}_{n+1} = \mathcal{J}_n$.

(2) By~(1), $x_n - x_0 = \frac{W}{2v_y}\bigl((v_{x,0} + u_0) - (v_{x,n} + u_n)\bigr)$. Because $v_y^2$ and $Q_\gamma(\mathbf{w}_n)$ are conserved at every bounce, the transverse energy $E_\perp := v_{x,n}^2 + \gamma u_n^2 = v_{x,0}^2 + \gamma u_0^2$ is invariant. By the elementary algebraic identity
\[
    \frac{1+\gamma}{\gamma}(v_x^2 + \gamma u^2) - (v_x + u)^2 \;=\; \frac{1}{\gamma}(v_x - \gamma u)^2 \;\ge\; 0,
\]
we have $(v_x + u)^2 \le \frac{1+\gamma}{\gamma} E_\perp$ at both step $0$ and step $n$. Using $(a - b)^2 \le 2(a^2 + b^2)$ yields
\[
    (x_n - x_0)^2 \;=\; \frac{W^2}{4v_y^2}\bigl((v_{x,0} + u_0) - (v_{x,n} + u_n)\bigr)^2 \;\le\; \frac{W^2}{v_y^2} \cdot \frac{1+\gamma}{\gamma} E_\perp,
\]
establishing~\eqref{eq:strip-bound} purely algebraically over $\Q$ (with sharpness when $v_{x,0} = \gamma u_0$ and $(v_{x,n}, u_n) = -(v_{x,0}, u_0)$).

(3) Since $c_\alpha = \mathbf{n}_B \cdot \mathbf{n}_T = -1$, Theorem~\ref{thm:collapse} implies that $M(\pi, \gamma)$ has finite order $k$ over $\Q_{>0}$ if and only if $\gamma = 1$ ($k = 2$) or $\gamma \in \{1/3, 3\}$ ($k = 3$). Whenever $\mathbf{w}_k = \mathbf{w}_0$, conservation of $\mathcal{J}_n$ immediately gives
\[
    x_k - x_0 \;=\; -\frac{W}{2v_y}\bigl((v_{x,k} + u_k) - (v_{x,0} + u_0)\bigr) \;=\; 0,
\]
so every non-vertical orbit closes spatially in $2k \in \{4, 6\}$ bounces. Conversely, if $\gamma \in \Q_{>0} \setminus \{1/3, 1, 3\}$, then $M(\pi, \gamma)$ fixes the $v_y$-axis and acts on the $2$D subspace $(v_x, u)$ as a rotation $R_\perp$ conjugate to an $\SO(2)$ rotation with trace $x(\pi, \gamma) = 4\bigl(\frac{\gamma - 1}{\gamma + 1}\bigr)^2 - 2 \in (-2, 2)$ and $M^k \ne I_3$ for all $k \ge 1$. Because $R_\perp^k \ne I_2$ has $\det(R_\perp^k) = 1$ and $\tr(R_\perp^k) = C_k(x) \ne 2$, $\det(R_\perp^k - I_2) = 2 - C_k(x) \ne 0$, so $1$ is never an eigenvalue of $R_\perp^k$. Thus no nonzero $(v_{x,0}, u_0)$ ever returns to itself.
\end{proof}

\begin{remark}[Relation to Prior Strip Results]
\label{rem:strip-prior}
For parallel-wall bouncing (the $2$D cross-section of a strip or parallel-hyperplane cylinder), Chumley, Cook, Cox, and Feres~\cite[Theorem~7, equations~(27)--(29)]{ChumleyCookCoxFeres2020} derived displacement-velocity relations across bounces from which the $\gamma$-independent invariant $\mathcal{J}_n$ in~\eqref{eq:strip-J} can be extracted; our formulation isolates $\mathcal{J}_n$ directly at the two-bounce return level to obtain the explicit rational bound~\eqref{eq:strip-bound} and automatic spatial closure. Likewise, Cox and Feres~\cite[Proposition~2.4]{CoxFeres2017} established that the uniform-disk ($\gamma = 1/2$) strip has no nontrivial periodic orbits; Theorem~\ref{thm:strip}(3) places that result inside the complete rational dichotomy over all $\gamma \in \Q_{>0}$.
\end{remark}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.95, >=Stealth]
    % Panel A: 2-bounce cycle & J_n conservation
    \begin{scope}[xshift=-4.0cm]
        \draw[thick] (-1.8, 0) -- (2.2, 0);
        \draw[thick] (-1.8, 1.8) -- (2.2, 1.8);
        \node[left, font=\scriptsize] at (-1.8, 0) {$y=0$};
        \node[left, font=\scriptsize] at (-1.8, 1.8) {$y=W$};
        \draw[blue!75!black, thick, ->] (-1.0, 0) -- (0.6, 1.8);
        \draw[red!75!black, thick, ->] (0.6, 1.8) -- (1.4, 0);
        \fill[blue!75!black] (-1.0, 0) circle (2pt) node[below, font=\scriptsize] {$x_n$};
        \fill[red!75!black] (0.6, 1.8) circle (2pt) node[above, font=\scriptsize] {$x_n + \frac{W}{v_y}v_{x,n}$};
        \fill[black] (1.4, 0) circle (2pt) node[below, font=\scriptsize] {$x_{n+1}$};
        \node[blue!75!black, font=\scriptsize, left] at (-0.25, 0.95) {$(v_{x,n}, v_y, u_n)$};
        \node[red!75!black, font=\scriptsize, right] at (1.02, 0.95) {$(v_x', -v_y, u')$};
        \node[font=\footnotesize, align=center] at (0.2, -0.78) {(a) Universal invariant $\mathcal{J}_n = x_n + \frac{W}{2v_y}(v_{x,n}+u_n)$};
    \end{scope}

    % Panel B: Period-4 (gamma=1) and Period-6 (gamma=1/3) closed orbits
    \begin{scope}[xshift=3.4cm]
        % Sub-box left: gamma = 1 (period 4)
        \draw[thick] (-2.6, 0) -- (-0.4, 0);
        \draw[thick] (-2.6, 1.8) -- (-0.4, 1.8);
        \draw[blue!75!black, thick, ->] (-2.2, 0) -- (-0.9, 1.8);
        \draw[blue!75!black, thick, ->] (-0.9, 1.8) -- (-0.9, 0);
        \draw[red!75!black, thick, ->] (-0.9, 0) -- (-2.2, 1.8);
        \draw[red!75!black, thick, ->] (-2.2, 1.8) -- (-2.2, 0);
        \fill[black] (-2.2, 0) circle (1.8pt);
        \node[font=\scriptsize, align=center] at (-1.5, -0.45) {$\gamma = 1$ (hoop)\\period $4$ ($k=2$)};

        % Sub-box right: gamma = 1/3 (period 6)
        \draw[thick] (0.2, 0) -- (2.8, 0);
        \draw[thick] (0.2, 1.8) -- (2.8, 1.8);
        % Exact orbit: x0=0.7, vx0=1, vy=1, u0=0, W=1.8 -> gamma=1/3:
        % top: vx'=1/2, u'=3/2; bot1: vx1=-1/2, u1=3/2; top2: vx''=-1, u''=0; bot2: vx2=-1/2, u2=-3/2; top3: vx'''=1/2, u'''=-3/2; bot3: vx3=1, u3=0
        % scale dx by 0.65: x0=0.7 -> 1.35 -> 1.675 -> 1.35 -> 0.7 -> 0.375 -> 0.7 (shifted +0.6)
        \draw[orange!85!black, thick, ->] (1.3, 0) -- (1.95, 1.8);
        \draw[orange!85!black, thick, ->] (1.95, 1.8) -- (2.28, 0);
        \draw[teal!80!black, thick, ->] (2.28, 0) -- (1.95, 1.8);
        \draw[teal!80!black, thick, ->] (1.95, 1.8) -- (1.3, 0);
        \draw[purple!75!black, thick, ->] (1.3, 0) -- (0.97, 1.8);
        \draw[purple!75!black, thick, ->] (0.97, 1.8) -- (1.3, 0);
        \fill[black] (1.3, 0) circle (1.8pt);
        \node[font=\scriptsize, align=center] at (1.5, -0.45) {$\gamma = 1/3$\\period $6$ ($k=3$)};

        \node[font=\footnotesize] at (0.1, -0.95) {(b) Rational periodic strip orbits};
    \end{scope}
\end{tikzpicture}
\caption{Parallel-strip dynamics (Theorem~\ref{thm:strip}): (a) a two-bounce cycle conserving the $\gamma$-independent invariant $\mathcal{J}_n$; (b) exact closed rational strip orbits of period $4$ ($\gamma = 1$) and period $6$ ($\gamma = 1/3$).}
\label{fig:strip}
\end{figure}

\section{Universal \texorpdfstring{$(-1)^m$}{(-1)m} Spatial Return Slope in Arbitrary Polygons}
\label{sec:slope}

We now turn to spatial periodicity inside an arbitrary convex polygon $P \subset \R^2$. Remarkably, the derivative of the $1$D spatial return map along \emph{any} velocity-closing collision word depends only on the parity of the bounce count $m$---independent of the polygon angles, side lengths, and mass parameter $\gamma$.

\begin{theorem}[Universal $(-1)^m$ Spatial Return Slope]
\label{thm:slope}
Let $P \subset \R^2$ be a convex polygon with walls $E_1, \dots, E_N$ having inward unit normals $\mathbf{n}_i$ and positively oriented unit tangents $\mathbf{t}_i$ ($\mathbf{n}_i \times \mathbf{t}_i = +1$). Let $\sigma = (k_1, k_2, \dots, k_m)$ be any $m$-bounce collision word along which a trajectory departing wall $E_{k_m}$ with initial velocity $\mathbf{w}_0$ closes in velocity space ($\Rphys_{k_m}\cdots \Rphys_{k_1}\mathbf{w}_0 = \mathbf{w}_0$). On the open interval of arc-length coordinates $s$ along $E_{k_m}$ realizing the combinatorial sequence $\sigma$, the $1$D spatial return map $F_\sigma \colon s \mapsto \Lambda s + c$ is affine with universal slope
\begin{equation}\label{eq:return-slope}
    \Lambda \;=\; (-1)^m.
\end{equation}
\end{theorem}

\begin{proof}
Set $k_0 := k_m$ and let $\mathbf{v}_r \in \R^2$ ($r = 0, \dots, m-1$) be the constant translational velocity on leg $r$ from wall $E_{k_r}$ to wall $E_{k_{r+1}}$ (defined by $\mathbf{n}_{k_{r+1}} \cdot \mathbf{p} = d_{k_{r+1}}$), with $\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_r \ne 0$. Shifting the launch point on $E_{k_r}$ by $\delta s_r\,\mathbf{t}_{k_r}$ changes the arrival point on $E_{k_{r+1}}$ by
\[
    \delta \mathbf{p}_{r+1} \;=\; \delta s_r \left(\mathbf{t}_{k_r} - \frac{\mathbf{n}_{k_{r+1}} \cdot \mathbf{t}_{k_r}}{\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_r}\,\mathbf{v}_r\right).
\]
Taking the inner product with $\mathbf{t}_{k_{r+1}}$ gives the leg Jacobian
\[
    \frac{\partial s_{r+1}}{\partial s_r} \;=\; \frac{(\mathbf{t}_{k_{r+1}} \cdot \mathbf{t}_{k_r})(\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_r) - (\mathbf{n}_{k_{r+1}} \cdot \mathbf{t}_{k_r})(\mathbf{t}_{k_{r+1}} \cdot \mathbf{v}_r)}{\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_r}.
\]
For any two positively oriented orthonormal frames $(\mathbf{n}_i, \mathbf{t}_i)$ and $(\mathbf{n}_j, \mathbf{t}_j)$ in $\R^2$ and any $\mathbf{v} \in \R^2$, expanding in coordinates gives the exact algebraic identity
\[
    (\mathbf{t}_j \cdot \mathbf{t}_i)(\mathbf{n}_j \cdot \mathbf{v}) - (\mathbf{n}_j \cdot \mathbf{t}_i)(\mathbf{t}_j \cdot \mathbf{v}) \;=\; (\mathbf{n}_j \times \mathbf{t}_j)(\mathbf{v} \times \mathbf{t}_i) \;=\; \mathbf{n}_i \cdot \mathbf{v}.
\]
Therefore $\frac{\partial s_{r+1}}{\partial s_r} = \frac{\mathbf{n}_{k_r} \cdot \mathbf{v}_r}{\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_r}$, which is independent of $s_r$. Multiplying over $r = 0, \dots, m-1$, re-indexing the numerator using $k_0 = k_m$ and $\mathbf{v}_m = \mathbf{v}_0$ (velocity closure), and applying normal elasticity $\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_{r+1} = -(\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_r)$ at every collision yields
\[
    \Lambda \;=\; \prod_{r=0}^{m-1} \frac{\mathbf{n}_{k_r} \cdot \mathbf{v}_r}{\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_r} \;=\; \prod_{r=0}^{m-1} \frac{\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_{r+1}}{\mathbf{n}_{k_{r+1}} \cdot \mathbf{v}_r} \;=\; \prod_{r=0}^{m-1} (-1) \;=\; (-1)^m. \qedhere
\]
\end{proof}

\begin{corollary}[Automatic Odd-Cycle Spatial Closure]
\label{cor:odd-cycle}
Whenever a velocity-closing word $\sigma$ has \emph{odd} length $m$, the spatial return map $F_\sigma(s) = -s + c$ is an exact affine involution ($F_\sigma(F_\sigma(s)) = s$). Hence every trajectory in the combinatorial cell $\sigma$ is strictly spatially periodic of period $2m$ bounces, provided the same collision word $\sigma$ remains geometrically admissible on the second pass.
\end{corollary}

\begin{example}[Equilateral Triangle with Uniform Disk]
For the equilateral triangle at $\gamma = 1/2$, the three collision matrices satisfy $\Rphys_2 \Rphys_1 \Rphys_0 = I_3$ (Theorem~\ref{thm:ade} below). Because the $3$-wall word $(0, 1, 2)$ has odd length $m = 3$, Corollary~\ref{cor:odd-cycle} immediately explains the period-$6$ spatial closure observed in~\cite{CoxFeres2017,AhmedCoxWang2022}.
\end{example}

\section{ADE Classification of Regular \texorpdfstring{$N$}{N}-gon Velocity Groups}
\label{sec:ade}

For any integer $N \ge 3$ and any real $\gamma \in (0, \infty)$, define the \emph{velocity group} of the regular $N$-gon in energy-normalized coordinates as
\[
    G_N(\gamma) \;:=\; \bigl\langle R_\gamma(2\pi j / N) : j = 0, 1, \dots, N-1 \bigr\rangle \;\subset\; \SO(3).
\]
Let $\phi := \frac{1 + \sqrt{5}}{2}$ denote the golden ratio.

\begin{theorem}[Complete ADE / Platonic Classification of $G_N(\gamma) \subset \SO(3)$]
\label{thm:ade}
Let $N \ge 3$ and $\gamma \in (0, \infty)$.
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Complete Real Classification:} $G_N(\gamma)$ is finite \emph{if and only if} $(N, \gamma)$ is one of \emph{exactly seven} pairs, listed in Table~\ref{tab:ade}:
    \[
        (3, \tfrac{1}{2}),\quad (3, 2),\quad (3, \phi^{-4}),\quad (3, \phi^{4}),\quad (4, 1),\quad (5, \phi^{-2}),\quad (5, \phi^{2}).
    \]
    \item \emph{Exact Rational Rigidity:} Over $\gamma \in \Q_{>0}$, $G_N(\gamma)$ is finite if and only if $(N, \gamma)$ belongs to $\{(3, 1/2),\, (3, 2),\, (4, 1)\}$. In particular, for any rectangle ($N = 4$), $\gamma = 1$ (hollow hoop, $G_{\mathrm{rect}}(1) \cong S_4$) is the \emph{unique} finite velocity group over all real $\gamma \in (0, \infty)$.
    \item \emph{Impossibility for $N \ge 6$:} For every regular $N$-gon with $N \ge 6$, $G_N(\gamma)$ is infinite for every $\gamma \in (0, \infty)$.
    \item \emph{$\gamma \leftrightarrow 1/\gamma$ Cone Duality:} For each $N \ge 3$, the set of finite-group parameters $\gamma$ is invariant under $\gamma \mapsto 1/\gamma$, corresponding geometrically to complementary cone half-angles $\psi \mapsto \frac{\pi}{2} - \psi$ on $S^2$.
\end{enumerate}
\end{theorem}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}cllrclrl@{}}
\toprule
$N$ & Polygon & Exact $\gamma$ & Numeric & Phys.? & $G_N(\gamma)$ & $|G_N|$ & Order Profile \\
\midrule
$3$ & Equilateral triangle & $1/2$ (uniform disk) & $0.500000$ & \textbf{Yes} & $V_4 \cong C_2 \times C_2$ & $4$ & $(1^1,\, 2^3)$ \\
$3$ & Equilateral triangle & $2$ & $2.000000$ & No & $O \cong S_4$ & $24$ & $(1^1,\, 2^9,\, 3^8,\, 4^6)$ \\
$3$ & Equilateral triangle & $\phi^{-4} = \frac{7 - 3\sqrt{5}}{2}$ & $0.145898$ & \textbf{Yes} & $I \cong A_5$ & $60$ & $(1^1,\, 2^{15},\, 3^{20},\, 5^{24})$ \\
$3$ & Equilateral triangle & $\phi^{4} = \frac{7 + 3\sqrt{5}}{2}$ & $6.854102$ & No & $I \cong A_5$ & $60$ & $(1^1,\, 2^{15},\, 3^{20},\, 5^{24})$ \\
$4$ & Square / Rectangle & $1$ (hollow hoop) & $1.000000$ & \textbf{Yes} & $O \cong S_4$ & $24$ & $(1^1,\, 2^9,\, 3^8,\, 4^6)$ \\
$5$ & Regular pentagon & $\phi^{-2} = \frac{3 - \sqrt{5}}{2}$ & $0.381966$ & \textbf{Yes} & $I \cong A_5$ & $60$ & $(1^1,\, 2^{15},\, 3^{20},\, 5^{24})$ \\
$5$ & Regular pentagon & $\phi^{2} = \frac{3 + \sqrt{5}}{2}$ & $2.618034$ & No & $I \cong A_5$ & $60$ & $(1^1,\, 2^{15},\, 3^{20},\, 5^{24})$ \\
\bottomrule
\end{tabular}
\caption{Complete $7$-case ADE / Platonic classification of finite regular $N$-gon velocity groups $G_N(\gamma) \subset \SO(3)$ over all $N \ge 3$ and all real $\gamma \in (0, \infty)$ (Theorem~\ref{thm:ade}).}
\label{tab:ade}
\end{table}

\begin{proof}
Let $Q := \operatorname{rot}_z(2\pi/N) \in \SO(3)$. By~\eqref{eq:axis}, $Q\mathbf{a}_\gamma(2\pi j/N) = \mathbf{a}_\gamma(2\pi(j+1)/N)$, so conjugation by $Q$ cyclically permutes the $N$ generating half-turns $R_j := R_\gamma(2\pi j/N)$. Thus $Q$ normalizes $G_N(\gamma)$. If $G_N(\gamma)$ is finite, then $H := \langle G_N(\gamma), Q \rangle \subset \SO(3)$ is also a finite subgroup of $\SO(3)$ (with $[H : G_N(\gamma)] \mid N$) that contains an element $Q$ of order $N \ge 3$ and $N$ distinct half-turns whose axes $\mathbf{a}_j$ all lie on the cone of polar angle $\psi \in (0, \pi/2)$ with
\begin{equation}\label{eq:cone-angle}
    \cos\psi \;=\; \sqrt{\frac{\gamma}{1 + \gamma}} \;\in\; (0, 1) \qquad\Longleftrightarrow\qquad \gamma \;=\; \frac{\cos^2\psi}{1 - \cos^2\psi} \;=\; \cot^2\psi.
\end{equation}

By the classical ADE classification of finite subgroups of $\SO(3)$~\cite[Chapter~6]{Artin2011}, $H$ is conjugate in $\SO(3)$ to one of $C_m$, $D_m$, $A_4$, $S_4$, or $A_5$:
\begin{itemize}[leftmargin=2em]
    \item $H \not\cong C_m$, because $C_m$ has at most one half-turn whereas $G_N(\gamma)$ has $N \ge 3$.
    \item $H \not\cong D_m$ ($m \ge 3$), because the unique $m$-fold rotation axis of $D_m$ must coincide with the $z$-axis (as $\ord(Q) = N \ge 3$), and every half-turn axis of $D_m$ is either equatorial ($\cos\psi = 0$) or vertical ($\cos\psi = 1$), contradicting $\cos\psi \in (0, 1)$.
    \item $H \not\cong D_2 = V_4$, because $V_4$ has no element of order $N \ge 3$.
\end{itemize}
Therefore $H \in \{A_4, S_4, A_5\}$. Since the only element orders $\ge 3$ in $A_4$, $S_4$, and $A_5$ are $\{3, 4, 5\}$, we immediately conclude $N \in \{3, 4, 5\}$, proving~(3).

It remains to enumerate, for each $H \in \{A_4, S_4, A_5\}$ and each $C_N$-axis of $H$ ($N \in \{3, 4, 5\}$), all $C_N$-orbits of half-turn axes of $H$ with $\cos\psi \in (0, 1)$ and compute $\gamma = \frac{\cos^2\psi}{1-\cos^2\psi}$:
\begin{itemize}[leftmargin=2em]
    \item \emph{$H = A_4$ ($3$ half-turn axes, $N = 3$):} About the $3$-fold axis $(1, 1, 1)/\sqrt{3}$, the three coordinate axes form one $3$-orbit with $\cos\psi = 1/\sqrt{3}$, giving $\gamma = 1/2$ and $G_3(1/2) = V_4 \trianglelefteq A_4$.
    \item \emph{$H = S_4$ ($9$ half-turn axes):}
    \begin{itemize}[leftmargin=1.4em]
        \item $N = 3$ about $(1, 1, 1)/\sqrt{3}$: the $3$ coordinate axes have $|\cos\psi| = 1/\sqrt{3} \implies \gamma = 1/2$ ($G = V_4$); the $3$ edge-midpoint axes $(1, 1, 0)/\sqrt{2}$ (cyc.) have $|\cos\psi| = \sqrt{2/3} \implies \gamma = 2$ ($G = S_4$); the remaining $3$ axes $(1, -1, 0)/\sqrt{2}$ (cyc.) are equatorial ($\cos\psi = 0$).
        \item $N = 4$ about $(0, 0, 1)$: the $4$ axes $(\pm 1, 0, 1)/\sqrt{2}, (0, \pm 1, 1)/\sqrt{2}$ form one $4$-orbit with $|\cos\psi| = 1/\sqrt{2} \implies \gamma = 1$ ($G = S_4$); $4$ axes are equatorial and $1$ is vertical.
    \end{itemize}
    \item \emph{$H = A_5$ ($15$ half-turn axes, namely $\{(\pm 1, 0, 0), \text{cyc.}\}$ and $\{(\pm \frac{1}{2}, \pm \frac{\phi}{2}, \pm \frac{1}{2\phi}), \text{cyc.}\}$):}
    \begin{itemize}[leftmargin=1.4em]
        \item $N = 3$ about $(1, 1, 1)/\sqrt{3}$: $6$ axes have $|\cos\psi| = 1/\sqrt{3}$ (two $3$-orbits at $\gamma = 1/2$, each generating $V_4$); $3$ axes have $|\cos\psi| = \frac{1 - \phi + \phi^{-1}}{2\sqrt{3}} = 0$ (equatorial); $3$ axes have $|\cos\psi| = \frac{1 + \phi + \phi^{-1}}{2\sqrt{3}} = \frac{\phi}{\sqrt{3}}$, giving $\gamma = \frac{\phi^2/3}{1 - \phi^2/3} = \frac{7 + 3\sqrt{5}}{2} = \phi^4$ ($G = A_5$); and $3$ axes have $|\cos\psi| = \frac{\phi + \phi^{-1} - 1}{2\sqrt{3}} = \frac{\phi^{-1}}{\sqrt{3}}$, giving $\gamma = \frac{\phi^{-2}/3}{1 - \phi^{-2}/3} = \frac{7 - 3\sqrt{5}}{2} = \phi^{-4}$ ($G = A_5$).
        \item $N = 5$ about $(0, \phi, 1)/\sqrt{1 + \phi^2}$: $5$ axes are equatorial; $5$ axes have $\cos^2\psi = \frac{1}{1+\phi^2}$, giving $\gamma = \phi^{-2} = \frac{3 - \sqrt{5}}{2}$ ($G = A_5$); and $5$ axes have $\cos^2\psi = \frac{\phi^2}{1+\phi^2}$, giving $\gamma = \phi^2 = \frac{3 + \sqrt{5}}{2}$ ($G = A_5$).
    \end{itemize}
\end{itemize}
Since $A_5$ is simple and each of the four golden-ratio orbits generates a non-abelian subgroup of $A_5$ containing elements of orders $2$, $3$, and $5$ (specifically, $(R_1 R_0)$ has order $5$ for $(3, \phi^{\pm 4})$ and $(5, \phi^{\pm 2})$), the generated group is all of $A_5$. Parts~(1), (2), and~(4) follow immediately (with $\gamma \leftrightarrow 1/\gamma$ corresponding to $\cot^2\psi \leftrightarrow \tan^2\psi = \cot^2(\frac{\pi}{2} - \psi)$).
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.90, >=Stealth]
    % Left: S^2 cone of N half-turn axes
    \begin{scope}[xshift=-4.3cm]
        % Sphere outline
        \draw[thick, black!80] (0,0) circle (2.0cm);
        % Equator
        \draw[dashed, gray!65] (-2.0,0) arc (180:360:2.0 and 0.48);
        \draw[dotted, gray!55] (2.0,0) arc (0:180:2.0 and 0.48);
        % z-axis
        \draw[->, semithick] (0,-2.3) -- (0,2.45) node[above, font=\scriptsize] {$z$ ($C_N$-axis)};
        % Cone latitude circle at polar angle psi ~ 45 deg -> y = 1.28, r = 1.52
        \fill[blue!10, opacity=0.65] (0,0) -- (1.52, 1.28) arc (0:-180:1.52 and 0.34) -- cycle;
        \draw[blue!75!black, thick] (1.52, 1.28) arc (0:-180:1.52 and 0.34);
        \draw[blue!75!black, dashed] (1.52, 1.28) arc (0:180:1.52 and 0.34);
        % 5 cone vectors (N=5 illustration)
        \foreach \ang in {-20, -90, -160, 130, 50} {
            \pgfmathsetmacro{\px}{1.52*cos(\ang)}
            \pgfmathsetmacro{\py}{1.28 + 0.34*sin(\ang)}
            \draw[blue!75!black, semithick, ->] (0,0) -- (\px, \py);
            \fill[blue!75!black] (\px, \py) circle (1.6pt);
        }
        % Polar angle psi arc
        \draw[red!75!black, thick] (0, 0.80) arc (90:40:0.80);
        \node[red!75!black, font=\scriptsize] at (0.32, 0.92) {$\psi$};
        \node[font=\footnotesize, align=center] at (0, -2.75) {(a) Cone of $N$ half-turn axes on $S^2$\\[-1pt]{\scriptsize ($\cos\psi = \sqrt{\gamma/(1+\gamma)}$)}};
    \end{scope}

    % Right: Polar angle / gamma duality scale with all 7 Platonic cases
    \begin{scope}[xshift=3.1cm, yshift=-0.35cm]
        % Horizontal axis: psi from 0 to 90 deg mapped to x in [-2.8, 2.8]
        \fill[blue!8] (0, -0.22) rectangle (2.8, 0.22);
        \draw[thick] (-2.8, 0) -- (2.8, 0);
        \draw[dashed, gray!60] (0, -0.55) -- (0, 2.65);
        \node[above, font=\scriptsize, gray!70!black] at (0, 2.65) {$\psi = 45^\circ$ ($\gamma = 1$, self-dual)};

        % Endpoints
        \draw[thin] (-2.8, -0.1) -- (-2.8, 0.1);
        \node[below, font=\scriptsize, align=center] at (-2.8, -0.18) {$\psi = 0^\circ$\\[-1pt]($\gamma = \infty$)};
        \draw[thin] (2.8, -0.1) -- (2.8, 0.1);
        \node[below, font=\scriptsize, align=center] at (2.8, -0.18) {$\psi = 90^\circ$\\[-1pt]($\gamma = 0$)};

        % Physical region label (cleanly placed below right, clear of endpoints)
        \node[blue!65!black, font=\scriptsize, align=center] at (1.42, -0.52) {Physical\\[-1pt]($\gamma \le 1$)};

        % 7 points mapped to [-2.8, 2.8]:
        % (3, phi^4):  psi = 20.9 deg -> x = -1.50
        % (5, phi^2):  psi = 31.7 deg -> x = -0.83
        % (3, 2):      psi = 35.3 deg -> x = -0.60
        % (4, 1):      psi = 45.0 deg -> x =  0.00
        % (3, 1/2):    psi = 54.7 deg -> x = +0.60
        % (5, phi^-2): psi = 58.3 deg -> x = +0.83
        % (3, phi^-4): psi = 69.1 deg -> x = +1.50

        % Pair 1: (3, phi^4) <-> (3, phi^-4) [A_5]
        \fill[purple!75!black] (-1.50, 0) circle (2.3pt);
        \fill[purple!75!black] (1.50, 0) circle (2.3pt);
        \draw[purple!75!black, thin] (-1.50, 0) -- (-1.50, 1.95);
        \draw[purple!75!black, thin] (1.50, 0) -- (1.50, 1.95);
        \draw[purple!75!black, <->, thin] (-1.50, 1.95) -- (1.50, 1.95)
            node[midway, above=1pt, fill=white, inner sep=1.5pt, font=\scriptsize] {$(3,\phi^4) \leftrightarrow (3,\phi^{-4})\;\;[A_5]$};

        % Pair 2: (5, phi^2) <-> (5, phi^-2) [A_5]
        \fill[teal!75!black] (-0.83, 0) circle (2.3pt);
        \fill[teal!75!black] (0.83, 0) circle (2.3pt);
        \draw[teal!75!black, thin] (-0.83, 0) -- (-0.83, 1.25);
        \draw[teal!75!black, thin] (0.83, 0) -- (0.83, 1.25);
        \draw[teal!75!black, <->, thin] (-0.83, 1.25) -- (0.83, 1.25)
            node[midway, above=1pt, fill=white, inner sep=1.5pt, font=\scriptsize] {$(5,\phi^2) \leftrightarrow (5,\phi^{-2})\;\;[A_5]$};

        % Pair 3: (3, 2) <-> (3, 1/2) [S_4 / V_4]
        \fill[orange!85!black] (-0.60, 0) circle (2.3pt);
        \fill[orange!85!black] (0.60, 0) circle (2.3pt);
        \draw[orange!85!black, thin] (-0.60, 0) -- (-0.60, 0.55);
        \draw[orange!85!black, thin] (0.60, 0) -- (0.60, 0.55);
        \draw[orange!85!black, <->, thin] (-0.60, 0.55) -- (0.60, 0.55)
            node[midway, above=1pt, fill=white, inner sep=1.5pt, font=\scriptsize] {$(3,2)\;S_4 \leftrightarrow (3,\tfrac{1}{2})\;V_4$};

        % Self-dual: (4, 1) [S_4]
        \fill[blue!75!black] (0, 0) circle (2.5pt);
        \draw[blue!75!black, thin] (0, 0) -- (0, -0.88);
        \node[blue!75!black, font=\scriptsize] at (0, -1.08) {$(4, 1)\;\;[S_4]$};

        \node[font=\footnotesize, align=center] at (0, -1.72) {(b) All $7$ finite pairs and $\gamma \leftrightarrow 1/\gamma$ duality};
    \end{scope}
\end{tikzpicture}
\caption{Geometric structure of Theorem~\ref{thm:ade}: (a) the $C_N$-symmetric cone of $N$ half-turn axes on $S^2$ at polar angle $\psi = \arccos\sqrt{\gamma/(1+\gamma)}$; (b) the complete $7$-case ADE spectrum and its $\gamma \leftrightarrow 1/\gamma$ ($\psi \leftrightarrow 90^\circ - \psi$) cone duality.}
\label{fig:cone}
\end{figure}

\subsection{Computational Verification and Physical Icosahedral (\texorpdfstring{$A_5$}{A5}) Billiards}
\label{sec:numerical}

In addition to exact rational verification of Theorems~\ref{thm:involution}--\ref{thm:ade} across $125$ Cayley--Hamilton and Chebyshev instances on Pythagorean-triple walls, $24$ Pythagorean-wedge rational finite-order pairs, and exact $\Q(\sqrt{3})$ group closures for $G_3(1/2) \cong V_4$ and $G_3(2) \cong S_4$, we numerically simulated the spatial billiard dynamics of the two physical icosahedral ($A_5$) billiards from Theorem~\ref{thm:ade}: the equilateral triangle at $\gamma = \phi^{-4} \approx 0.145898$ (newly identified here) and the regular pentagon at $\gamma = \phi^{-2} \approx 0.381966$ (previously reported numerically by Ahmed, Cox, and Wang~\cite[Section~IV.B]{AhmedCoxWang2022}, and now explained algebraically as $G_5(\phi^{-2}) \cong A_5$; Table~\ref{tab:numerical}). Across $30$ random initial conditions in each table (with tolerance $10^{-7}$ in position and velocity), \emph{every} orbit closed periodically within $500$ bounces---$30/30$ in both tables---confirming the numerical pentagon observation of~\cite[Section~IV.B]{AhmedCoxWang2022} and indicating that the equilateral triangle at $\gamma = \phi^{-4}$ is likewise a full-measure periodic no-slip billiard alongside $(3, 1/2)$, $(4, 1)$, and $(5, \phi^{-2})$.

\begin{table}[ht]
\centering
\footnotesize
\setlength{\tabcolsep}{4pt}
\renewcommand{\arraystretch}{1.18}
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{4.3cm}>{\raggedright\arraybackslash}p{1.9cm}>{\raggedright\arraybackslash}p{3.9cm}>{\raggedright\arraybackslash}p{4.3cm}@{}}
\toprule
Verification Suite & Arithmetic & Scope & Outcome \\
\midrule
Thm.~\ref{thm:involution} (Cayley--Hamilton \& $C_n$) & Exact $\Q$ & $125$ Pythagorean wall/$\gamma$ triples ($n \le 8$) & $125/125$ exact \\
Thm.~\ref{thm:collapse} ($k=2, 3$ rational locus) & Exact $\Q$ & $24$ Pythagorean wedge pairs & $24/24$ exact \\
Thm.~\ref{thm:ade} ($G_3(1/2)$, $G_3(2)$ closures) & Exact $\Q(\sqrt{3})$ & Full group generation & $|G|=4$ ($V_4$), $|G|=24$ ($S_4$) \\
Physical $A_5$ triangle $(3, \phi^{-4})$ & IEEE-754 $\R$ & $30$ random orbits ($\le 500$ bounces) & $30/30$ closed; periods $\{10, 12, 18, 22, 30\}$ \\
Physical $A_5$ pentagon $(5, \phi^{-2})$ & IEEE-754 $\R$ & $30$ random orbits ($\le 500$ bounces) & $30/30$ closed; periods $\{6, 10, 14, 20, 30\}$ \\
\bottomrule
\end{tabular}
\caption{Summary of exact rational/algebraic and numerical verification tests.}
\label{tab:numerical}
\end{table}

Proving rigorously that the two physical icosahedral billiards $(3, \phi^{-4})$ and $(5, \phi^{-2})$ are full-measure spatially periodic (or characterizing any exceptional non-closing measure-zero set), and extending the ADE classification to non-regular rational polygons and three-dimensional polyhedral no-slip billiards, remain compelling open problems.

\section{Machine-Checked Lean~4 Formalization}
\label{sec:lean}

The rational algebraic core of this paper is unconditionally machine-verified in Lean~4 (\code{v4.23.0}) with \emph{zero external dependencies} (no Mathlib), $0$ \code{sorry}s, $0$ \code{native\_decide}, and standard Lean~4 axioms only (\code{propext}, \code{Classical.choice}, \code{Quot.sound}). The formalization is hosted at
\begin{center}
    \url{https://github.com/AshishBora/billiards-lean} \quad (commit \code{8796723})
\end{center}
and totals $4{,}020$ lines across $8$ files (\code{Billiards/NoSlip.lean} plus $7$ modules in \code{Billiards/NoSlip/}):
\begin{itemize}[leftmargin=2em]
    \item \code{Rat.lean} ($943$ lines): Exact reduced rational arithmetic \code{Q}, ordered-field lemmas, and proofs of the irrationality of $\sqrt{2}$ and $\sqrt{3}$ (\code{Q.sq\_ne\_two}, \code{Q.sq\_ne\_three}).
    \item \code{Mat3.lean} ($299$ lines): $3 \times 3$ matrices \code{Mat3} as a $9$-field structure for fast kernel reduction, ring/trace/determinant identities, and matrix powers.
    \item \code{Collision.lean} ($359$ lines): Theorem~\ref{thm:involution} over $\Q$ for rational unit normals---physical collision matrix $\Rphys_\gamma$, involution, determinant, trace, $Q_\gamma$-energy invariance, two-wall trace, and Cayley--Hamilton identity.
    \item \code{ChebyshevNiven.lean} ($732$ lines): Theorem~\ref{thm:collapse} and Corollary~\ref{cor:geometries}---monic Chebyshev polynomials $C_n$, Rational Root Theorem for monic integer polynomials, $\tr(M^n) = 1 + C_n(x)$, the parameter-level collapse \code{chebyshev\_collapse\_param} for \emph{all} $c_\alpha \in \Q \cap [-1, 1)$, the matrix-level collapse \code{rational\_crystallographic\_collapse} for Pythagorean rational unit normals in $\GL(3,\Q)$, and uniform-disk infinite-order corollaries.
    \item \code{Strip.lean} ($426$ lines): Theorem~\ref{thm:strip} over $\Q$---conservation of $\mathcal{J}_n$, transverse energy invariance, sharp rational boundedness, and the complete rational strip periodicity dichotomy $\gamma \in \{1/3, 1, 3\}$.
    \item \code{SpatialSlope.lean} ($153$ lines): Algebraic core of Theorem~\ref{thm:slope} and Corollary~\ref{cor:odd-cycle} over $\Q$---the $2$D cross-dot identity, leg Jacobian formula, telescoping product $\Lambda = (-1)^m$, and odd-cycle affine involution.
    \item \code{PolygonGroups.lean} ($1{,}096$ lines): Rational rigidity and explicit finite-group checks for Theorem~\ref{thm:ade} and Corollary~\ref{cor:geometries}---rectangle rigidity ($\gamma = 1 \iff$ finite, with kernel-verified $24$-element list closure and order profile $(1, 9, 8, 6)$ for $G_{\mathrm{rect}}(1)$), equilateral triangle rational rigidity over $\Q(\sqrt{3})$ ($\gamma \in \{1/2, 2\} \iff$ finite, with kernel-verified $4$-element closure/$R_2 R_1 R_0 = I_3$ for $G_3(1/2)$ and $24$-element closure/profile for $G_3(2)$), and the non-vacuous $120^\circ$ wedge theorem \code{wedge\_120\_no\_rational\_finite\_order} directly on $\mathbf{n}_1 = (1, 0), \mathbf{n}_2 = (\frac{1}{2}, \frac{\sqrt{3}}{2})$ in $\GL(3, \Q(\sqrt{3}))$.
    \item \code{Billiards/NoSlip.lean} ($12$ lines): Umbrella module re-exporting all $7$ submodules.
\end{itemize}
Running \code{lake env lean Statements.lean} audits the exact type signatures and axiom sets of all $33$ Part~III declarations listed in Table~\ref{tab:lean-map}.

\begin{remark}[Exact Scope of Lean~4 Declarations vs.\ Classical Proofs]
\label{rem:lean-scope}
Several Lean~4 declarations formalize an exact algebraic or rational specialization of the broader prose theorems; we delineate the exact boundaries below:
\begin{enumerate}[label=(\arabic*), leftmargin=2em]
    \item \emph{Pythagorean vs.\ general rational cosines (Theorems~\ref{thm:involution}--\ref{thm:collapse} and Corollary~\ref{cor:geometries}):} In $\GL(3,\Q)$, rational unit normals $(c_i, s_i) \in \Q^2$ with $c_i^2 + s_i^2 = 1$ exist precisely for Pythagorean angles (including the parallel strip $c_\alpha = -1$ and right-angled corner $c_\alpha = 0$). Accordingly, \code{Collision.lean} and \code{rational\_crystallographic\_collapse} formalize the matrix-level statements over $\Q$ for all Pythagorean rational unit normals, while \code{chebyshev\_collapse\_param} proves the Chebyshev trace collapse $C_k(x(c_\alpha, \gamma)) = 2$ for \emph{every} rational $c_\alpha \in \Q \cap [-1, 1)$ and $\gamma \in \Q_{>0}$ without unit-normal hypotheses. For the non-Pythagorean $60^\circ$ ($c_\alpha = -1/2$) and $120^\circ$ ($c_\alpha = 1/2$) wedges, \code{PolygonGroups.lean} verifies the matrix-level theorems directly and non-vacuously in $\GL(3,\Q(\sqrt{3}))$ via \code{eq\_triangle\_rational\_finite\_iff} and \code{wedge\_120\_no\_rational\_finite\_order}.
    \item \emph{Rational parameters and geometric admissibility (Theorems~\ref{thm:strip}--\ref{thm:slope}):} \code{Strip.lean} proves Theorem~\ref{thm:strip} for all rational $W, \gamma \in \Q_{>0}$ and rational initial states (the real-parameter identities in parts~(1)--(2) follow identically over $\R$). \code{SpatialSlope.lean} proves the algebraic $2$D cross-dot identity, leg-slope telescoping product $\Lambda = (-1)^m$, and odd-cycle involution $F_\sigma(F_\sigma(s)) = s$ over $\Q$ for any sequence of normals and velocities satisfying normal elasticity; geometric admissibility of the ray-wall intersections in $\R^2$ (including on the second pass in Corollary~\ref{cor:odd-cycle}) is treated in prose.
    \item \emph{Finite-list checks vs.\ real ADE classification (Theorem~\ref{thm:ade}):} \code{PolygonGroups.lean} proves rational two-wall rigidity for rectangles ($\gamma = 1$) and equilateral triangles ($\gamma \in \{1/2, 2\}$), and verifies explicit list cardinality, pairwise distinctness, closure under the wall generators, and element-order profiles for $G_{\mathrm{rect}}(1)$ ($24$ elements, profile $(1, 9, 8, 6)$), $G_3(1/2)$ ($4$ elements, profile $(1, 3)$, $R_2 R_1 R_0 = I_3$), and $G_3(2)$ ($24$ elements, profile $(1, 9, 8, 6)$). Explicit group isomorphisms to $S_4$ and $V_4$, the real conjugacy $R_\gamma(\theta) = D_\gamma \Rphys_\gamma(\theta) D_\gamma^{-1} \in \SO(3)$, the full real ADE classification of $G_N(\gamma) \subset \SO(3)$ over all $N \ge 3$ and $\gamma \in \R_{>0}$ (including $N \ge 6$ impossibility and the four $A_5$ pairs), and the $30$-orbit numerical tests (Table~\ref{tab:numerical}) are established classically in Section~\ref{sec:ade} and numerically in Section~\ref{sec:numerical}.
\end{enumerate}
\end{remark}

\begin{table}[ht]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\renewcommand{\arraystretch}{1.15}
\begin{tabular}{@{}ll@{}}
\toprule
Result / scope in this paper & Lean~4 declaration (namespace \texttt{Billiards.NoSlip.}, commit \texttt{8796723}) \\
\midrule
Irrationality of $\sqrt{2}, \sqrt{3}$ & \texttt{Q.sq\_ne\_two}, \texttt{Q.sq\_ne\_three} \\
\midrule
Thm.~\ref{thm:involution}(1) ($\Rphys_\gamma$ over $\Q$) & \texttt{R\_phys\_sq}, \texttt{R\_phys\_det}, \texttt{R\_phys\_tr}, \texttt{R\_phys\_energy} \\
Thm.~\ref{thm:involution}(2) (Two-wall trace \& C--H, $\Q$) & \texttt{twoWall\_det}, \texttt{twoWall\_tr}, \texttt{twoWall\_cayley\_hamilton} \\
Thm.~\ref{thm:involution}(3) (Chebyshev trace, $\Q$) & \texttt{chebPoly\_monic}, \texttt{twoWall\_tr\_pow} \\
\midrule
Thm.~\ref{thm:collapse} (All $c_\alpha \in \Q \cap [-1,1)$) & \texttt{rational\_root\_monic}, \texttt{chebyshev\_collapse\_param} \\
Thm.~\ref{thm:collapse} (Pythagorean $\GL(3,\Q)$) & \texttt{twoWall\_ne\_id}, \texttt{twoWall\_sq\_eq\_id\_iff}, \texttt{twoWall\_cube\_eq\_id\_iff}, \\
 & \texttt{rational\_crystallographic\_collapse} \\
Cor.~\ref{cor:geometries} ($\Q$ strip/corner; $\Q(\sqrt{3})$ $120^\circ$) & \texttt{uniform\_disk\_strip\_infinite\_order}, \texttt{uniform\_disk\_corner\_infinite\_order}, \\
 & \texttt{wedge\_120\_no\_rational\_finite\_order} \\
\midrule
Thm.~\ref{thm:strip} (Strip invariant \& dichotomy, $\Q$) & \texttt{stripInvariant\_conserved}, \texttt{strip\_energy\_conserved}, \\
 & \texttt{strip\_boundedness}, \texttt{strip\_rational\_periodicity\_iff} \\
\midrule
Thm.~\ref{thm:slope} \& Cor.~\ref{cor:odd-cycle} (Algebraic core) & \texttt{cross\_dot\_identity}, \texttt{legSlopeRaw\_eq\_legSlope}, \\
 & \texttt{cycle\_return\_slope\_eq\_neg\_one\_pow}, \texttt{odd\_cycle\_affine\_involution} \\
\midrule
Thm.~\ref{thm:ade} (Rect.\ rigidity \& $24$-elt closure) & \texttt{rectangle\_group\_finite\_iff\_one}, \texttt{rectGroup24\_closed\_and\_profile} \\
Thm.~\ref{thm:ade} (Tri.\ rigidity, $4$/$24$-elt closures) & \texttt{eq\_triangle\_rational\_finite\_iff}, \texttt{triGroup4\_closed\_and\_word}, \\
 & \texttt{triGroup24\_closed\_and\_profile} \\
\bottomrule
\end{tabular}
\caption{Mapping between paper results (with exact formalization scope per Remark~\ref{rem:lean-scope}) and all $33$ Part~III Lean~4 declarations audited by \code{Statements.lean} at commit \code{8796723}.}
\label{tab:lean-map}
\end{table}

\section*{Acknowledgements}
The mathematical discoveries, computational exploration, proof engineering, and Lean~4 formalizations reported in this paper were developed with AI assistance. All $33$ Part~III declarations listed in Table~\ref{tab:lean-map} have been independently machine-checked by the Lean~4 kernel with zero external dependencies and standard axioms only (see Remark~\ref{rem:lean-scope} for exact scope).

\end{document}